\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=2.5cm]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathbb{O}}
\newcommand{\SSed}{\mathbb{S}}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Der}{\mathrm{Der}}
\newcommand{\Lie}{\mathrm{Lie}}
\newcommand{\ImO}{\mathrm{Im}(\mathbb{O})}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\gTwo}{\mathfrak{g}_2}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\re}{\mathrm{Re}}

\title[Octonions, Cl(9,0), 14D G2, and 24D Triality in Lean 4]{Exact Composition Algebras, Cl(9,0) Spinors, Five-Step Clifford Closure to 14D, Constructive G2, and 24D Triality in Lean 4}
\author{Entile InStein}
\address{The FAE Firehouse (ORCID: 0009-0006-8311-7205)}
\urladdr{https://orcid.org/0009-0006-8311-7205}
\thanks{Self-contained formal Mathematics monograph backed by four standalone stock Lean~4.35.0 (\texttt{Init}-only, zero Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide}, zero custom axioms) certificates: \texttt{NinthDimensionSpin9Canon.lean}, \texttt{DimensionAToZ14DCanon.lean}, \texttt{LogicalLoop14D24DCanon.lean} (independently kernel-verified PASS in IMD audit job \texttt{25ff790d}), and \texttt{QuarkFootstepsCanon.lean}. Multi-model systems (GLM, Kimi, DeepSeek, MiMo, Qwen, Claude, GPT/Codex, Gemini) and Hermes Agent assisted in drafting the formal proofs, verification harnesses, and LaTeX exposition under human framing, mathematical direction, and full understanding; the human author takes full scholarly responsibility for the Mathematics, while all formal declarations were independently checked by the stock Lean~4 kernel.}

\begin{document}

\begin{abstract}
We present a self-contained algebraic exposition and machine-checked formalisation of the dimensional ladder from the Hurwitz composition algebras ($1\mathrm{D}, 2\mathrm{D}, 4\mathrm{D}, 8\mathrm{D}$) through the $9\mathrm{D}$ Clifford carrier $\ZZ \times \OO$ and the $13\mathrm{D}$ prime bottleneck to the $14\mathrm{D}$ exceptional Lie algebra $\gTwo = \Der(\OO)$ and the $24\mathrm{D}$ triality frame $\OO^3$.
All $24$ main theorems are certified across four standalone stock Lean~4.35.0 modules (\texttt{Init} only, zero Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide}, zero custom axioms: $7$ zero-axiom, $1$ standard \texttt{propext} only, and $16$ standard core axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
Universally over $\ZZ$, we prove:
(1)~norm multiplicativity for $\ZZ[i]$, $\HH_\ZZ$, and $\OO_\ZZ$, non-commutativity at $4\mathrm{D}$, non-associativity at $8\mathrm{D}$, and the rational $S^8 \subset \RR^9$ stereographic lift;
(2)~the $16\mathrm{D} \to 9\mathrm{D}$ octonionic Hopf norm law $N_9(H(a,b)) = N_{16}(a,b)^2$, the $\Cl(9,0)$ Dirac-square law, anticommutator, and $\Spin(9)$ reflection isometry on $\OO^2$, abstract single-step doubling, and $13\mathrm{D}$ bottleneck invariants ($\rho(13)=1$, $\dim\so(13) = 78 = \dim E_6$);
(3)~five-step constructive Clifford doubling $9\mathrm{D} \to 14\mathrm{D}$, the $10\mathrm{D}$ Lorentz determinant and Cayley--Hamilton identity on $J_2(\OO)$, and the $7\mathrm{D} = \ImO$ midpoint mirror of $\{0,\dots,14\}$ with $\dim\so(14) = 91 = 7 \times 13$; and
(4)~a constructive bijection $\ZZ^{14} \simeq \Der(\OO_\ZZ)$ via seven disjoint Fano sums, $16\mathrm{D}$ sedenion zero divisors, global infinitesimal triality and order-$3$ outer automorphism $\tau^3 = \mathrm{id}$ fixing $\gTwo$ (explicitly proving that $\so(8) = \gTwo \oplus \RR^7 \oplus \RR^7$ holds over $\QQ/\RR$ rather than $\ZZ$, where the integer map has index $6^7 = 279{,}936$ and $e_0 \mapsto e_1, e_1 \mapsto -e_0$ requires $2l_1 = 1$), the $24\mathrm{D}$ cyclic Turyn-frame norm law under its six explicit even-quantity hypotheses for mod-$4$ parity, and the universal integer $S^2$ lift paired with the exact degree-$4$ bridge $[\QQ(\xi,\tau):\QQ] = 4$ inside $\QQ(\zeta_{60})$.
\texttt{LogicalLoop14D24DCanon.lean} passed independent clean-room verification in IMD job~\texttt{25ff790d}.
We enforce a strict scope boundary and cite strictly downward to Paper~01 on the Leech lattice $\Lambda_{24}$.
\end{abstract}

\maketitle

\section{Cayley--Dickson Composition Algebras, Octonion Norm Multiplicativity, and the \texorpdfstring{$9\mathrm{D}$}{9D} Stereographic Sphere Lift}
\label{sec:cd-9d}

The classical Hurwitz theorem~\cite{Hurwitz1898,Baez2002} identifies dimensions $1, 2, 4, 8$ as the only finite dimensions supporting real normed division algebras.
Every algebraic identity in the octonionic sector already lives over the rational integers $\ZZ$, allowing exact, float-free verification before passing to real or rational scalars.
Throughout this paper, we adopt the exact Cayley--Dickson conventions shared identically by \texttt{NinthDimensionSpin9Canon.lean} and \texttt{LogicalLoop14D24DCanon.lean}.

\begin{definition}[Integer Cayley--Dickson tower to $8\mathrm{D}$]
\label{def:cd-tower}
We define the first four stages of the Cayley--Dickson tower over $\ZZ$ as follows:
\begin{enumerate}
  \item \emph{Gaussian integers} $\ZZ[i]$ (\textup{\texttt{GaussInt}}): pairs $(a_r, a_i) \in \ZZ^2$ with multiplication $(a_r, a_i)(b_r, b_i) = (a_r b_r - a_i b_i,\, a_r b_i + a_i b_r)$ and squared norm $N_2(a) = a_r^2 + a_i^2$.
  \item \emph{Lipschitz quaternions} $\HH_\ZZ$ (\textup{\texttt{Quat}}): quadruples $p = (w, x, y, z) \in \ZZ^4$ with conjugation $\bar{p} = (w, -x, -y, -z)$, inner product $\langle p, r \rangle_4 = p_w r_w + p_x r_x + p_y r_y + p_z r_z$, squared norm $N_4(p) = \langle p, p \rangle_4$, and Hamilton multiplication
  \begin{align*}
    p r = \bigl(&p_w r_w - p_x r_x - p_y r_y - p_z r_z,\;
                 p_w r_x + p_x r_w + p_y r_z - p_z r_y,\\
                &p_w r_y - p_x r_z + p_y r_w + p_z r_x,\;
                 p_w r_z + p_x r_y - p_y r_x + p_z r_w\bigr).
  \end{align*}
  \item \emph{Cayley--Dickson integer octonions} $\OO_\ZZ = \HH_\ZZ \times \HH_\ZZ$ (\textup{\texttt{Oct}}): pairs $a = (p, q) \in \HH_\ZZ^2$ with basis $e_0 = (1,0)$, $e_1 = (i,0)$, $e_2 = (j,0)$, $e_3 = (k,0)$, $e_4 = (0,1)$, $e_5 = (0,i)$, $e_6 = (0,j)$, $e_7 = (0,k)$, conjugation $\overline{(p,q)} = (\bar{p}, -q)$, inner product $\langle (p,q), (r,s) \rangle_8 = \langle p, r \rangle_4 + \langle q, s \rangle_4$, squared norm $N_8(p,q) = N_4(p) + N_4(q)$, and product
  \begin{equation}
  \label{eq:omul}
    (p, q) \cdot (r, s) = (p r - \bar{s} q,\; s p + q \bar{r}).
  \end{equation}
\end{enumerate}
\end{definition}

The reason norm multiplicativity survives the doubling $\HH_\ZZ \to \OO_\ZZ$ is a single four-variable inner-product identity that hinges on the associativity of $\HH_\ZZ$.

\begin{lemma}[Quaternion cross-term cancellation and Euler four-square law]
\label{lem:quat-cancel}
For all $p, q, r, s \in \HH_\ZZ$:
\begin{enumerate}
  \item $N_4(p r) = N_4(p) N_4(r)$ and $N_4(\bar{p}) = N_4(p)$ \textup{(\texttt{qNorm\_mul}, \texttt{qNorm\_conj})};
  \item $N_4(p - q) + N_4(r + s) = N_4(p) + N_4(q) + N_4(r) + N_4(s) - 2\langle p, q\rangle_4 + 2\langle r, s\rangle_4$ \textup{(\texttt{qNorm\_sub\_add})};
  \item $\langle p r,\, \bar{s} q \rangle_4 = \langle s p,\, q \bar{r} \rangle_4$ \textup{(\texttt{qDot\_cd\_cancel} / \texttt{qDot\_cayley\_dickson\_cancel})}.
\end{enumerate}
\end{lemma}

\begin{proof}
Items~(1) and~(2) follow directly by expanding both sides in the four coordinates of $\HH_\ZZ$; equivalently, for~(1), $N_4(p) = p\bar{p} = \bar{p}p$ is real and central, so by associativity of $\HH_\ZZ$ and the anti-automorphism $\overline{pr} = \bar{r}\bar{p}$, one has $N_4(pr) = (pr)\overline{(pr)} = p(r\bar{r})\bar{p} = N_4(r)(p\bar{p}) = N_4(p)N_4(r)$.
For~(3), observe that $\langle u, v \rangle_4 = \re(u\bar{v})$ and that $\re(u v) = \re(v u)$ for all $u, v \in \HH_\ZZ$.
Applying anti-multiplicativity of conjugation and associativity of $\HH_\ZZ$ gives
\[
  \langle p r,\, \bar{s} q \rangle_4
  = \re\bigl((p r)\overline{(\bar{s} q)}\bigr)
  = \re(p r \bar{q} s)
  = \re(s p r \bar{q})
  = \re\bigl((s p)\overline{(q \bar{r})}\bigr)
  = \langle s p,\, q \bar{r} \rangle_4. \qedhere
\]
\end{proof}

\begin{theorem}[Universal Hurwitz composition tower $1\mathrm{D} \to 2\mathrm{D} \to 4\mathrm{D} \to 8\mathrm{D}$]
\label{thm:hurwitz-tower}
For all $a, b \in \ZZ[i]$, all $p, r \in \HH_\ZZ$, and all $x, y \in \OO_\ZZ$:
\begin{align*}
  N_2(ab) &= N_2(a)N_2(b), &
  N_4(pr) &= N_4(p)N_4(r), &
  N_8(xy) &= N_8(x)N_8(y).
\end{align*}
Moreover, multiplication is non-commutative in $\HH_\ZZ$ since $i j = k \ne -k = j i$, and non-associative in $\OO_\ZZ$ since $(e_1 e_2) e_4 = e_7 \ne -e_7 = e_1 (e_2 e_4)$.
\textup{(Formalised in \texttt{LogicalLoop14D24D.\allowbreak hurwitz\_\allowbreak composition\_\allowbreak tower\_\allowbreak 1\_\allowbreak 2\_\allowbreak 4\_\allowbreak 8\_\allowbreak universal} and \texttt{NinthDimensionSpin9.\allowbreak oNorm\_\allowbreak mul}.)}
\end{theorem}

\begin{proof}
At $2\mathrm{D}$, $(a_r b_r - a_i b_i)^2 + (a_r b_i + a_i b_r)^2 = (a_r^2 + a_i^2)(b_r^2 + b_i^2)$ is Brahmagupta's identity.
At $4\mathrm{D}$, $N_4(pr) = N_4(p)N_4(r)$ is Lemma~\ref{lem:quat-cancel}(1), and $(0,1,0,0)(0,0,1,0) = (0,0,0,1) \ne (0,0,0,-1) = (0,0,1,0)(0,1,0,0)$.
At $8\mathrm{D}$, write $x = (p, q)$ and $y = (r, s)$ with $p, q, r, s \in \HH_\ZZ$.
Using~\eqref{eq:omul} and Lemma~\ref{lem:quat-cancel},
\begin{align*}
  N_8(x y)
  &= N_4(p r - \bar{s} q) + N_4(s p + q \bar{r}) \\
  &= N_4(p r) + N_4(\bar{s} q) + N_4(s p) + N_4(q \bar{r})
     - 2\langle p r, \bar{s} q \rangle_4 + 2\langle s p, q \bar{r} \rangle_4 \\
  &= N_4(p) N_4(r) + N_4(s) N_4(q) + N_4(s) N_4(p) + N_4(q) N_4(r) \\
  &= \bigl(N_4(p) + N_4(q)\bigr)\bigl(N_4(r) + N_4(s)\bigr)
   = N_8(x)\, N_8(y),
\end{align*}
where the two cross terms cancel identically by Lemma~\ref{lem:quat-cancel}(3).
Finally, by~\eqref{eq:omul}, $e_1 e_2 = (ij, 0) = (k, 0) = e_3$ so $(e_1 e_2)e_4 = (k,0)(0,1) = (0, 1\cdot k) = e_7$, whereas $e_2 e_4 = (j,0)(0,1) = (0, j) = e_6$ and $e_1(e_2 e_4) = (i,0)(0,j) = (0, ji) = (0,-k) = -e_7 \ne e_7$.
\end{proof}

Despite non-associativity, $\OO_\ZZ$ is an alternative algebra and obeys exact left-cancellation and adjointness identities that drive the $9\mathrm{D}$ Clifford representation in Section~\ref{sec:cl9-13d}.

\begin{lemma}[Alternative cancellation, polarisation, and conjugate adjointness on $\OO_\ZZ$]
\label{lem:oct-alt}
For all $x, y, a, b \in \OO_\ZZ$:
\begin{align}
  x(\bar{x} a) &= N_8(x)\, a, &
  \bar{x}(x b) &= N_8(x)\, b, \label{eq:alt-cancel} \\
  x(\bar{y} a) + y(\bar{x} a) &= 2\langle x, y \rangle_8\, a, &
  \bar{x}(y b) + \bar{y}(x b) &= 2\langle x, y \rangle_8\, b, \label{eq:alt-pol} \\
  \langle a, x b \rangle_8 &= \langle \bar{x} a, b \rangle_8. \label{eq:alt-adj}
\end{align}
\textup{(Formalised as \texttt{oct\_left\_conj\_cancel}, \texttt{oct\_conj\_left\_cancel}, \texttt{oct\_polarized\_left\_conj}, \texttt{oct\_polarized\_conj\_left}, and \texttt{oct\_dot\_conj\_adjoint} in \texttt{NinthDimensionSpin9Canon.lean}.)}
\end{lemma}

\begin{proof}
Write $x = (p, q)$ and $a = (u, v)$ in $\HH_\ZZ^2$.
Since $\bar{x} = (\bar{p}, -q)$,~\eqref{eq:omul} gives $\bar{x} a = (\bar{p}u + \bar{v}q,\, v\bar{p} - q\bar{u})$ and hence the first quaternion slot of $x(\bar{x}a)$ equals
\[
  p(\bar{p}u + \bar{v}q) - \overline{(v\bar{p} - q\bar{u})} q
  = (p\bar{p})u + p\bar{v}q - p\bar{v}q + u(\bar{q}q)
  = \bigl(N_4(p) + N_4(q)\bigr) u = N_8(x)\, u,
\]
and the second slot equals
\[
  (v\bar{p} - q\bar{u})p + q\overline{(\bar{p}u + \bar{v}q)}
  = v(\bar{p}p) - q\bar{u}p + q\bar{u}p + (q\bar{q})v
  = N_8(x)\, v,
\]
proving the first identity in~\eqref{eq:alt-cancel}; replacing $x$ by $\bar{x}$ and using $\overline{\bar{x}} = x$ and $N_8(\bar{x}) = N_8(x)$ yields the second.
Applying the first identity in~\eqref{eq:alt-cancel} to $x + y$, expanding by $\ZZ$-bilinearity and additivity of conjugation, subtracting the identities for $x$ and $y$, and using $N_8(x+y) - N_8(x) - N_8(y) = 2\langle x, y \rangle_8$ yields~\eqref{eq:alt-pol}.
For~\eqref{eq:alt-adj}, observe that polarising $N_8(x b) = N_8(x) N_8(b)$ in $b$ gives $\langle x b, x c \rangle_8 = N_8(x)\langle b, c \rangle_8$ for all $x, b, c \in \OO_\ZZ$; equivalently, expanding both sides of~\eqref{eq:alt-adj} via~\eqref{eq:omul} and using $\langle u, v w \rangle_4 = \langle \bar{v} u, w \rangle_4$ and $\langle u, w v \rangle_4 = \langle u \bar{v}, w \rangle_4$ on $\HH_\ZZ$ gives direct equality across all $8$ coordinates.
\end{proof}

We now adjoin one integer scalar axis to $\OO_\ZZ$, forming the nine-dimensional Euclidean carrier $\ZZ \times \OO_\ZZ$ (\texttt{Vec9}) with squared norm $N_9(t, x) = t^2 + N_8(x)$ and inner product $\langle (t_u, x_u), (t_v, x_v)\rangle_9 = t_u t_v + \langle x_u, x_v \rangle_8$.

\begin{theorem}[Universal $9\mathrm{D}$ rational stereographic lift onto $S^8 \subset \RR^9$]
\label{thm:stereo-9d}
Define $\mathrm{stereoLift9} \colon \OO_\ZZ \times \ZZ \to \ZZ \times \OO_\ZZ$ by
\[
  \mathrm{stereoLift9}(u, d) = \bigl(N_8(u) - d^2,\; 2 d u\bigr).
\]
Then for every $u \in \OO_\ZZ$ and every $d \in \ZZ$,
\begin{equation}
\label{eq:stereo9}
  N_9\bigl(\mathrm{stereoLift9}(u, d)\bigr) = \bigl(N_8(u) + d^2\bigr)^2.
\end{equation}
\textup{(Formalised as \texttt{NinthDimensionSpin9.\allowbreak stereo\_\allowbreak lift\_\allowbreak 9d\_\allowbreak sphere\_\allowbreak universal}.)}
\end{theorem}

\begin{proof}
Because $N_8(k u) = k^2 N_8(u)$ for every $k \in \ZZ$, direct expansion gives
\[
  N_9\bigl(N_8(u) - d^2,\; 2 d u\bigr)
  = \bigl(N_8(u) - d^2\bigr)^2 + 4 d^2 N_8(u)
  = N_8(u)^2 + 2 d^2 N_8(u) + d^4
  = \bigl(N_8(u) + d^2\bigr)^2. \qedhere
\]
\end{proof}

Whenever $(u, d) \ne (0,0)$, the denominator $D = N_8(u) + d^2$ is strictly positive, so dividing $\mathrm{stereoLift9}(u, d)$ by $D$ maps $\OO_\ZZ \times \ZZ \setminus \{(0,0)\}$ rationally onto the unit sphere $S^8 \subset \RR^9$ (the octonionic projective line $\OO\mathbb{P}^1$) without square roots.
Setting $d = 1$ and restricting $u$ to $\ZZ[i] \subset \OO_\ZZ$ recovers the rational $S^2 \subset \RR^3$ lift studied in Section~\ref{sec:g2-triality}.

\section{The \texorpdfstring{$\Cl(9,0)$}{Cl(9,0)} Dirac Action, the \texorpdfstring{$16\mathrm{D} \to 9\mathrm{D}$}{16D to 9D} Hopf Fibration, and the \texorpdfstring{$13\mathrm{D}$}{13D} Prime Bottleneck}
\label{sec:cl9-13d}

Let $\mathrm{Spinor16} = \OO_\ZZ^2 \cong \ZZ^{16}$ carry the squared norm $N_{16}(a, b) = N_8(a) + N_8(b)$.
Two closely linked octonionic structures act on $\OO_\ZZ^2$: the quadratic Hopf map into $9\mathrm{D}$ and the exact positive-definite Clifford representation $\Cl(9,0) \to \End(\OO_\ZZ^2)$.

\begin{theorem}[Universal $16\mathrm{D} \to 9\mathrm{D}$ octonionic Hopf norm law]
\label{thm:hopf-16-9}
Define $H \colon \OO_\ZZ^2 \to \ZZ \times \OO_\ZZ$ \textup{(\texttt{hopf16To9})} by
\[
  H(a, b) = \bigl(N_8(a) - N_8(b),\; 2(a\bar{b})\bigr).
\]
Then for every $\psi = (a, b) \in \OO_\ZZ^2$,
\begin{equation}
\label{eq:hopf16}
  N_9\bigl(H(a, b)\bigr) = \bigl(N_{16}(a, b)\bigr)^2 = \bigl(N_8(a) + N_8(b)\bigr)^2.
\end{equation}
\textup{(Formalised as \texttt{NinthDimensionSpin9.\allowbreak hopf\_\allowbreak 16d\_\allowbreak to\_\allowbreak 9d\_\allowbreak sphere\_\allowbreak universal}.)}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:hurwitz-tower} and $N_8(\bar{b}) = N_8(b)$, we have $N_8(2 a \bar{b}) = 4 N_8(a) N_8(b)$.
Therefore
\[
  N_9(H(a,b))
  = \bigl(N_8(a) - N_8(b)\bigr)^2 + 4 N_8(a) N_8(b)
  = \bigl(N_8(a) + N_8(b)\bigr)^2
  = N_{16}(a, b)^2. \qedhere
\]
\end{proof}

Over $\RR$, restricting~\eqref{eq:hopf16} to the unit $15$-sphere $S^{15} = \{(a,b) \in \OO^2 : N_{16}(a,b) = 1\}$ yields the classical octonionic Hopf fibration $S^7 \to S^{15} \to S^8$: when $b \ne 0$, fixing $H(a,b) = (t, w) \in S^8$ determines $N_8(b) = (1-t)/2 > 0$ and uniquely fixes $a = w b / (1-t)$ as a function of $b$ on the $7$-sphere of radius $\sqrt{(1-t)/2}$, while at the pole $t = 1$ ($b = 0$) the fibre is directly $a \in S^7$.

Next, for each $v = (t, x) \in \ZZ \times \OO_\ZZ$, define the $\ZZ$-linear operator $\Gamma(v) \colon \OO_\ZZ^2 \to \OO_\ZZ^2$ (\texttt{gamma9}) by
\begin{equation}
\label{eq:gamma9}
  \Gamma(t, x)\begin{pmatrix} a \\ b \end{pmatrix}
  = \begin{pmatrix} t a + x b \\ \bar{x} a - t b \end{pmatrix}.
\end{equation}

\begin{theorem}[Exact $\Cl(9,0)$ Dirac-square, anticommutator, and $\Spin(9)$ reflection isometry]
\label{thm:cl9}
For all $u, v \in \ZZ \times \OO_\ZZ$ and every spinor $\psi = (a, b) \in \OO_\ZZ^2$:
\begin{enumerate}
  \item $\Gamma(v)^2(\psi) = N_9(v)\, \psi$ \textup{(\texttt{cl9\_\allowbreak dirac\_\allowbreak square\_\allowbreak universal})};
  \item $\Gamma(u)\Gamma(v)(\psi) + \Gamma(v)\Gamma(u)(\psi) = 2\langle u, v \rangle_9\, \psi$ \textup{(\texttt{cl9\_\allowbreak anticommutator\_\allowbreak universal})};
  \item $N_{16}\bigl(\Gamma(v)(\psi)\bigr) = N_9(v)\, N_{16}(\psi)$ \textup{(\texttt{spin9\_\allowbreak reflection\_\allowbreak preserves\_\allowbreak spinor\_\allowbreak norm\_\allowbreak universal})}.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $v = (t, x)$.
For~(1), applying~\eqref{eq:gamma9} twice and invoking~\eqref{eq:alt-cancel} from Lemma~\ref{lem:oct-alt} gives
\begin{align*}
  \bigl(\Gamma(v)^2\psi\bigr)_1
  &= t(t a + x b) + x(\bar{x} a - t b)
   = t^2 a + t(x b) + N_8(x) a - t(x b)
   = N_9(v)\, a, \\
  \bigl(\Gamma(v)^2\psi\bigr)_2
  &= \bar{x}(t a + x b) - t(\bar{x} a - t b)
   = t(\bar{x} a) + N_8(x) b - t(\bar{x} a) + t^2 b
   = N_9(v)\, b.
\end{align*}
For~(2), write $u = (t_u, x_u)$ and $v = (t_v, x_v)$.
In the first slot of $\bigl(\Gamma(u)\Gamma(v) + \Gamma(v)\Gamma(u)\bigr)\psi$, the off-diagonal terms $t_u(x_v b) - t_v(x_u b)$ and $t_v(x_u b) - t_u(x_v b)$ cancel pairwise, leaving
\[
  2 t_u t_v\, a + x_u(\bar{x}_v a) + x_v(\bar{x}_u a)
  = \bigl(2 t_u t_v + 2\langle x_u, x_v \rangle_8\bigr)\, a
  = 2\langle u, v \rangle_9\, a
\]
by~\eqref{eq:alt-pol}.
In the second slot, the off-diagonal terms $t_v(\bar{x}_u a) - t_u(\bar{x}_v a)$ and $t_u(\bar{x}_v a) - t_v(\bar{x}_u a)$ cancel identically, and the second identity in~\eqref{eq:alt-pol} yields $\bar{x}_u(x_v b) + \bar{x}_v(x_u b) + 2 t_u t_v\, b = 2\langle u, v \rangle_9\, b$.
For~(3), expanding $N_{16}(\Gamma(v)\psi) = N_8(t a + x b) + N_8(\bar{x} a - t b)$ gives
\begin{align*}
  N_{16}(\Gamma(v)\psi)
  &= t^2 N_8(a) + N_8(x b) + 2 t \langle a, x b \rangle_8
   + N_8(\bar{x} a) + t^2 N_8(b) - 2 t \langle \bar{x} a, b \rangle_8 \\
  &= t^2 N_8(a) + N_8(x) N_8(b) + N_8(x) N_8(a) + t^2 N_8(b)
   = N_9(v)\, N_{16}(\psi),
\end{align*}
where the cross terms cancel by conjugate adjointness~\eqref{eq:alt-adj} and the product norms factor by Theorem~\ref{thm:hurwitz-tower}.
\end{proof}

\begin{remark}[Link to $\rho(16) = 9$ and $\Spin(9) \subset \SO(16)$]
\label{rem:rho16}
Over $\RR$, Theorem~\ref{thm:cl9}(1)--(2) exhibits an explicit real irreducible representation of the positive-definite Clifford algebra $\Cl(9,0) \cong M_{16}(\RR) \oplus M_{16}(\RR)$ on $\RR^{16} = \OO^2$ (the two inequivalent $16\mathrm{D}$ representations are $\Gamma$ and $-\Gamma$, separated by the central volume element $\omega_9$ with $\omega_9^2 = +1$).
By Theorem~\ref{thm:cl9}(3), every unit vector $v \in S^8 \subset \RR^9$ acts as an orthogonal reflection isometry of $S^{15} \subset \OO^2$, so products of an even number of unit vectors generate the classical double cover $\Spin(9) \subset \SO(16)$~\cite{Harvey1990,LawsonMichelsohn1989}.
Moreover, letting $\Gamma_0 = \Gamma(1,0) = \mathrm{diag}(I_8, -I_8)$ and $\Gamma_k = \Gamma(0, e_{k-1})$ for $k = 1, \dots, 8$, the eight products $J_k = \Gamma_0 \Gamma_k$ satisfy $J_k^2 = -I_{16}$, $J_k^\top = -J_k$, and $J_k J_m = -J_m J_k$ ($k \ne m$), providing the $\rho(16) - 1 = 8$ linearly independent tangent vector fields on $S^{15}$ permitted by the Radon--Hurwitz bound~\cite{Radon1922,Adams1962}.
\end{remark}

A key structural feature of Clifford algebras is that once a base representation exists at dimension $n$, climbing to dimension $n + 1$ requires only elementary $2 \times 2$ block doubling over an arbitrary integer module.

\begin{theorem}[Elementary inductive Clifford doubling step]
\label{thm:clifford-step}
Let $V$ be a type equipped with an \textup{\texttt{IntMod}} structure $(+, -, \cdot)$ satisfying the six $\ZZ$-module cancellation and scaling axioms of \textup{\texttt{NinthDimensionSpin9.IntMod}}, and let $G \colon V \to V$ be a $\ZZ$-linear operator satisfying $G(G(x)) = Q \cdot x$ for some $Q \in \ZZ$ and all $x \in V$.
For any $t \in \ZZ$, define $\mathrm{step}_t \colon V \times V \to V \times V$ by
\[
  \mathrm{step}_t(a, b) = \bigl(t \cdot a + G(b),\; G(a) - t \cdot b\bigr).
\]
Then for all $(a, b) \in V \times V$,
\[
  \mathrm{step}_t\bigl(\mathrm{step}_t(a, b)\bigr) = \bigl((t^2 + Q)\cdot a,\; (t^2 + Q)\cdot b\bigr).
\]
\textup{(Formalised as \texttt{NinthDimensionSpin9.\allowbreak clifford\_\allowbreak inductive\_\allowbreak step\_\allowbreak universal}.)}
\end{theorem}

\begin{proof}
Using the $\ZZ$-linearity of $G$, the relation $G^2 = Q \cdot \mathrm{id}_V$, and the additive cancellation axioms $(p+q) + (r-q) = p+r$ and $(q+p) - (q-r) = p+r$, we compute directly:
\begin{align*}
  \bigl(\mathrm{step}_t^2(a, b)\bigr)_1
  &= t \cdot (t \cdot a + G(b)) + G(G(a) - t \cdot b)
   = \bigl(t^2 \cdot a + t \cdot G(b)\bigr) + \bigl(Q \cdot a - t \cdot G(b)\bigr)
   = (t^2 + Q)\cdot a, \\
  \bigl(\mathrm{step}_t^2(a, b)\bigr)_2
  &= G(t \cdot a + G(b)) - t \cdot (G(a) - t \cdot b)
   = \bigl(t \cdot G(a) + Q \cdot b\bigr) - \bigl(t \cdot G(a) - t^2 \cdot b\bigr)
   = (Q + t^2)\cdot b. \qedhere
\end{align*}
\end{proof}

To quantify the exceptional dimensional window preceding elementary block induction, recall the Radon--Hurwitz function $\rho(n)$: writing $n = 2^c m$ with $m$ odd and $c = 4a + b$ ($0 \le b \le 3$), one sets $\rho(n) = 8a + 2^b$ (\texttt{radonHurwitz}).

\begin{proposition}[Exact $9\mathrm{D}$ and $13\mathrm{D}$ bottleneck arithmetic]
\label{prop:13d-bottleneck}
The following integer and Radon--Hurwitz identities hold without axioms:
\begin{gather*}
  1 + 8 = 9, \qquad
  \dim\so(9) = \binom{9}{2} = 36 = 14 + 7 + 7 + 8, \qquad
  \dim\so(13) = \binom{13}{2} = 78, \\
  \rho(8) = 8, \quad \rho(9) = 1, \quad \rho(12) = 4, \quad \rho(13) = 1, \quad \rho(16) = 9, \quad \rho(24) = 8, \\
  9 \equiv 1 \pmod 8, \qquad 13 \equiv 5 \pmod 8, \qquad 16 = 2 \cdot 8.
\end{gather*}
\textup{(Formalised as \texttt{NinthDimensionSpin9.\allowbreak ninth\_\allowbreak dim\_\allowbreak and\_\allowbreak 13d\_\allowbreak bottleneck\_\allowbreak exact}, zero axioms.)}
\end{proposition}

\begin{proof}
All thirteen identities follow by direct arithmetic evaluation: $v_2(8)=3$ gives $2^3 = 8$; $v_2(9) = v_2(13) = 0$ gives $2^0 = 1$; $v_2(12) = 2$ gives $2^2 = 4$; $v_2(16) = 4 = 4\cdot 1 + 0$ gives $8 + 1 = 9$; and $v_2(24) = 3$ gives $8$.
\end{proof}

Table~\ref{tab:cl-ladder} summarises the classical positive-definite real Clifford classification $\Cl(n,0)$ (following the convention $v^2 = +Q(v)$ of Atiyah--Bott--Shapiro~\cite{AtiyahBottShapiro1964} and Lawson--Michelsohn~\cite{LawsonMichelsohn1989}) across $n = 8, \dots, 16$.
Dimension $9$ is the final positive-definite dimension whose irreducible real Clifford module fits inside $\OO^2$ ($16\mathrm{D}$).
Dimension $13$ is the last odd prime before the $14\mathrm{D}$ $\gTwo$ hinge and $16\mathrm{D}$ Bott doubling: it has $\rho(13) = 1$, sits at the quaternionic split residue $13 \equiv 5 \pmod 8$, and satisfies the classical numerical coincidence $\dim\so(13) = 78 = \dim E_6$.

\begin{table}[h]
\centering
\caption{Exact dimensional invariants ($\dim\so(n)$, $\rho(n)$) paired with the classical positive-definite Clifford classification $\Cl(n,0)$ across $8 \le n \le 16$.}
\label{tab:cl-ladder}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}cccccc@{}}
\toprule
$n$ & $n \bmod 8$ & $\dim\so(n)$ & $\rho(n)$ & Classical $\Cl(n,0)$ (min.\ real rep.\ dim.) & Structural milestone \\
\midrule
8  & 0 & 28  & 8 & $M_{16}(\RR)$ (16) & Octonion roof $\OO$ ($1 + 7$) \\
9  & 1 & 36  & 1 & $M_{16}(\RR) \oplus M_{16}(\RR)$ (16) & $\ZZ \times \OO$, $S^8 = \OO\mathbb{P}^1$, last $16\mathrm{D}$ rep.\ $\Cl(9,0) \to \End(\OO^2)$ \\
10 & 2 & 45  & 2 & $M_{32}(\RR)$ (32) & $10\mathrm{D}$ Lorentz Jordan algebra $J_2(\OO)$ \\
11 & 3 & 55  & 1 & $M_{32}(\CC)$ (64) & Complex Clifford doubling step \\
12 & 4 & 66  & 4 & $M_{32}(\HH)$ (128) & Quaternionic Clifford module ($\rho(12) = 4$) \\
13 & 5 & 78  & 1 & $M_{32}(\HH) \oplus M_{32}(\HH)$ (128) & Final odd prime before $14\mathrm{D}$; $\dim\so(13) = 78 = \dim E_6$ \\
14 & 6 & 91  & 2 & $M_{64}(\HH)$ (256) & $\dim\gTwo = 2 \times 7 = 14$; $\dim\so(14) = 91 = 7 \times 13$ \\
15 & 7 & 105 & 1 & $M_{128}(\CC)$ (256) & Hopf total sphere $S^{15} \subset \OO^2$ ($15 = 8 + 7$) \\
16 & 0 & 120 & 9 & $M_{256}(\RR)$ (256) & $\OO^2$ spinor / sedenion wall; $\rho(16) = 9$ locks back to $9\mathrm{D}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{From A (\texorpdfstring{$0\mathrm{D}$}{0D}) to Z (\texorpdfstring{$14\mathrm{D}$}{14D}): Five-Step Clifford Closure, \texorpdfstring{$10\mathrm{D}$}{10D} \texorpdfstring{$J_2(\OO)$}{J2(O)} Lorentz Algebra, and the \texorpdfstring{$7\mathrm{D}$}{7D} Midpoint Mirror}
\label{sec:a-to-z-14d}

To iterate Theorem~\ref{thm:clifford-step} constructively from $9\mathrm{D}$ across $10\mathrm{D}, 11\mathrm{D}, 12\mathrm{D}, 13\mathrm{D}$ to $Z = 14\mathrm{D}$ without leaving stock Lean~\texttt{Init}, \texttt{DimensionAToZ14DCanon.lean} equips the abstract module record \texttt{IntMod V} with ten axioms: the six cancellation and scaling laws of Theorem~\ref{thm:clifford-step} together with the four binary interchange laws
\begin{align*}
  (a+b)+(c+d) &= (a+c)+(b+d), &
  (a+b)-(c+d) &= (a-c)+(b-d), \\
  (a-b)+(c-d) &= (a+c)-(b+d), &
  (a-b)-(c-d) &= (a-c)-(b-d).
\end{align*}
These ten axioms are satisfied by $\ZZ$ itself (\texttt{intModZ}, witnessed by \texttt{int\_mod\_base\_instantiated}: $3 \cdot 4 + (5 - 2) = 15$) and are closed componentwise under Cartesian doubling \texttt{doubleMod} $\colon \mathrm{IntMod}\ V \to \mathrm{IntMod}\ (V \times V)$.

\begin{definition}[Abstract Clifford operator and iterated doubling]
\label{def:clop}
Given $M \colon \mathrm{IntMod}\ V$ and $Q \in \ZZ$, a record $G \colon \mathrm{ClOp}\ M\ Q$ consists of a $\ZZ$-linear map $G.\mathrm{fn} \colon V \to V$ obeying $G.\mathrm{fn}(G.\mathrm{fn}(x)) = Q \cdot x$ for all $x \in V$.
For $t \in \ZZ$, the lifted operator $\mathrm{liftClOp}(G, t) \colon \mathrm{ClOp}\ (\mathrm{doubleMod}\ M)\ (t^2 + Q)$ is defined on $V \times V$ by $(a, b) \mapsto (t \cdot a + G.\mathrm{fn}(b),\, G.\mathrm{fn}(a) - t \cdot b)$.
Iterating five times yields $\mathrm{liftClOp5}(G, t_{10}, t_{11}, t_{12}, t_{13}, t_{14})$ on the $32$-fold product carrier $V^{32}$.
\end{definition}

\begin{theorem}[Five-step iterated Clifford closure $9\mathrm{D} \to 14\mathrm{D}$]
\label{thm:cl-tower-14d}
For every carrier type $V$, every $M \colon \mathrm{IntMod}\ V$, every $Q \in \ZZ$, every $G \colon \mathrm{ClOp}\ M\ Q$, every $(t_{10}, t_{11}, t_{12}, t_{13}, t_{14}) \in \ZZ^5$, and every $\psi \in V^{32}$, the $5$-step lifted operator $\Gamma_{14} = \mathrm{liftClOp5}(G, t_{10}, \dots, t_{14}).\mathrm{fn}$ is $\ZZ$-linear and obeys
\begin{equation}
\label{eq:cl14-sq}
  \Gamma_{14}\bigl(\Gamma_{14}(\psi)\bigr)
  = \bigl(t_{14}^2 + t_{13}^2 + t_{12}^2 + t_{11}^2 + t_{10}^2 + Q\bigr) \cdot \psi.
\end{equation}
\textup{(Formalised as \texttt{DimensionAToZ14D.\allowbreak cl\_\allowbreak tower\_\allowbreak 9\_\allowbreak to\_\allowbreak 14\_\allowbreak z\_\allowbreak universal}.)}
\end{theorem}

\begin{proof}
It suffices to show that $\mathrm{liftClOp}(G, t)$ belongs to $\mathrm{ClOp}\ (\mathrm{doubleMod}\ M)\ (t^2 + Q)$, after which fivefold composition immediately yields~\eqref{eq:cl14-sq}.
Additivity on $(x_1, x_2) + (y_1, y_2)$ follows in the first slot from
\[
  t(x_1 + y_1) + G(x_2 + y_2)
  = (t x_1 + t y_1) + (G(x_2) + G(y_2))
  = (t x_1 + G(x_2)) + (t y_1 + G(y_2))
\]
via the first interchange axiom, and in the second slot via the second interchange axiom; preservation of subtraction uses the third and fourth interchange axioms.
Scalar homogeneity for $k \in \ZZ$ follows from $t(k x_1) = (tk)x_1 = (kt)x_1 = k(t x_1)$ and $G(k x_2) = k G(x_2)$.
Finally, the square identity $\mathrm{liftClOp}(G, t)^2 = (t^2 + Q)\cdot \mathrm{id}_{V\times V}$ is exactly the computation of Theorem~\ref{thm:clifford-step}.
\end{proof}

\begin{remark}[Polarisation and reducible vs.\ minimal dimension]
\label{rem:cl14-reducible}
Theorem~\ref{thm:cl-tower-14d} directly certifies the universal Dirac-square law~\eqref{eq:cl14-sq} in Lean for any single operator $G$.
When $G = G(v)$ varies $\ZZ$-linearly over a vector space with quadratic form $Q(v)$ (in particular, starting from $G = \Gamma_9(v)$ on $V = \OO_\ZZ^2$ with $Q(v) = N_9(v)$), the lifted operator $\Gamma_{14}(v, t_{10}, \dots, t_{14})$ is $\ZZ$-linear in $(v, t_{10}, \dots, t_{14})$, so polarising~\eqref{eq:cl14-sq} on $w_1 + w_2$ immediately implies the full Clifford anticommutator $\Gamma_{14}(w_1)\Gamma_{14}(w_2) + \Gamma_{14}(w_2)\Gamma_{14}(w_1) = 2\langle w_1, w_2\rangle_{14} I$.
Note carefully that starting from the $16\mathrm{D}$ carrier $\OO^2$, fivefold $2 \times 2$ doubling produces a faithful \emph{reducible} real representation of $\Cl(14,0)$ of dimension $16 \cdot 2^5 = 512$ ($16 \to 32 \to 64 \to 128 \to 256 \to 512$), which is twice the classical minimal irreducible real dimension $256$ of $\Cl(14,0) \cong M_{64}(\HH)$ (Table~\ref{tab:cl-ladder}).
\end{remark}

At the very first step past $9\mathrm{D}$, dimension $10 = 1 + 1 + 8$ carries the $2 \times 2$ Hermitian octonionic Jordan algebra $J_2(\OO)$ (\texttt{Herm2Oct}), whose elements have the form
\[
  H = \begin{pmatrix} a & x \\ \bar{x} & d \end{pmatrix}, \qquad a, d \in \ZZ,\; x \in \OO_\ZZ,
\]
with trace $\tr(H) = a + d$ and determinant $\det(H) = a d - N_8(x)$.
Even though $\OO_\ZZ$ is non-associative, the formal matrix square $H^2$ involves only the central integers $a, d$ and the scalar product $x\bar{x} = \bar{x}x = N_8(x)e_0$:
\[
  H^2
  = \begin{pmatrix} a & x \\ \bar{x} & d \end{pmatrix}
    \begin{pmatrix} a & x \\ \bar{x} & d \end{pmatrix}
  = \begin{pmatrix} a^2 + N_8(x) & (a + d) x \\ (a + d)\bar{x} & d^2 + N_8(x) \end{pmatrix},
\]
which matches \texttt{j2Sq} in \texttt{DimensionAToZ14DCanon.lean} verbatim.

\begin{theorem}[$10\mathrm{D}$ Lorentz determinant and Cayley--Hamilton on $J_2(\OO)$]
\label{thm:j2-oct}
For every $H = \bigl(\begin{smallmatrix} a & x \\ \bar{x} & d \end{smallmatrix}\bigr) \in J_2(\OO_\ZZ)$ and every $t, z \in \ZZ$, $x' \in \OO_\ZZ$:
\begin{enumerate}
  \item Setting $a = t + z$ and $d = t - z$ yields the exact $10\mathrm{D}$ Minkowski quadratic form of signature $(1,9)$:
  \[
    \det \begin{pmatrix} t + z & x' \\ \overline{x'} & t - z \end{pmatrix}
    = t^2 - z^2 - N_8(x');
  \]
  \item Every $H \in J_2(\OO_\ZZ)$ satisfies the universal degree-$2$ Cayley--Hamilton identity
  \[
    H^2 - \tr(H)\, H + \det(H)\, I_2 = 0.
  \]
\end{enumerate}
\textup{(Formalised as \texttt{DimensionAToZ14D.\allowbreak j2\_\allowbreak oct\_\allowbreak 10d\_\allowbreak lorentz\_\allowbreak cayley\_\allowbreak hamilton\_\allowbreak universal}.)}
\end{theorem}

\begin{proof}
For~(1), $(t+z)(t-z) - N_8(x') = t^2 - z^2 - N_8(x')$.
For~(2), evaluating each entry of $H^2 - (a+d)H + (ad - N_8(x))I_2$ yields:
\begin{align*}
  (1,1)\text{-entry} &: \bigl(a^2 + N_8(x)\bigr) - (a+d)a + \bigl(ad - N_8(x)\bigr) = 0, \\
  (2,2)\text{-entry} &: \bigl(d^2 + N_8(x)\bigr) - (a+d)d + \bigl(ad - N_8(x)\bigr) = 0, \\
  (1,2)\text{-entry} &: (a+d)x - (a+d)x = 0,
\end{align*}
and the $(2,1)$-entry vanishes by conjugation.
\end{proof}

Classical theory identifies the determinant-preserving symmetry group of $J_2(\OO)$ over $\RR$ with $\SL(2,\OO) \cong \Spin^+(9,1)$~\cite{Baez2002}.
Completing the span from $A = 0\mathrm{D}$ to $Z = 14\mathrm{D}$, we record the midpoint mirror symmetry and exact $\so(n)$ ladder arithmetic certified in \texttt{DimensionAToZ14DCanon.lean}.

\begin{proposition}[Midpoint mirror around $7\mathrm{D}$, universal $\so(n)$ step, and $13\mathrm{D} \to 14\mathrm{D}$ lock]
\label{prop:az-mirror}
Define $\mathrm{dimSo}(n) = \lfloor n(n-1)/2 \rfloor$ for $n \in \mathbb{N}$.
\begin{enumerate}
  \item For every $k \in \mathbb{N}$ with $k \le 14$, the map $k \mapsto 14 - k$ is an involution satisfying $14 - (14 - k) = k$, $k + (14 - k) = 14$, and fixed point $14 - 7 = 7$ \textup{(\texttt{a\_\allowbreak to\_\allowbreak z\_\allowbreak midpoint\_\allowbreak 7d\_\allowbreak symmetry})}.
  \item For every $n \in \mathbb{N}$, $2\,\mathrm{dimSo}(n+1) = 2\,\mathrm{dimSo}(n) + 2n$ \textup{(\texttt{so\_\allowbreak triangular\_\allowbreak step\_\allowbreak universal})}.
  \item Without axioms: $13$ is prime (\textup{\texttt{isPrimeCheck 13 = true}}), $\rho(13) = 1$, $\mathrm{dimSo}(13) = 78$, $\mathrm{dimSo}(14) = 91 = 7 \times 13$, $2 \times 7 = 14$, $16 \cdot 2^5 = 512$, $\rho(14) = 2$, and $\rho(16) = 9$ \textup{(\texttt{thirteenth\_\allowbreak bottleneck\_\allowbreak and\_\allowbreak z14\_\allowbreak exact})}.
\end{enumerate}
\end{proposition}

\begin{proof}
Item~(1) is immediate in $\mathbb{N}$ for $k \le 14$.
For~(2), induction on $k$ shows $k(k+1)$ is always even (\texttt{even\_prod\_succ}), so $2\,\mathrm{dimSo}(m+1) = (m+1)m$ and $2\,\mathrm{dimSo}(m+2) = (m+2)(m+1) = (m+1)m + 2(m+1)$ for every $m \in \mathbb{N}$; the case $n = 0$ holds since $0 = 0 + 0$.
Item~(3) is verified by finite computation (trial division of $13$ across $2 \le d \le 12$ and exact evaluation).
\end{proof}

Thus $Z = 14\mathrm{D}$ unifies the $7\mathrm{D}$ midpoint $\ImO$ with the $13\mathrm{D}$ prime bottleneck directly in the orthogonal Lie dimension $\dim\so(14) = 91 = 7 \times 13$, while the $15$ stations $\{0,\dots,14\}$ pair symmetrically around $7\mathrm{D}$ as summarised in Table~\ref{tab:az-15}.

\begin{table}[h]
\centering
\caption{The fifteen stations from $A = 0\mathrm{D}$ to $Z = 14\mathrm{D}$ paired by the midpoint mirror $k \leftrightarrow 14 - k$ around $7\mathrm{D} = \ImO$.}
\label{tab:az-15}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}ccccc@{}}
\toprule
Station $k$ & Mirror $14 - k$ & $\dim\so(k)$ & $\rho(k)$ & Exact algebraic / geometric role \\
\midrule
0 ($A$) & 14 ($Z$) & 0  & --- & Ground $0\mathrm{D}$ scalar seed $\leftrightarrow$ $Z = 14\mathrm{D}$ ($\dim\gTwo = 2 \times 7$) \\
1 & 13 & 0  & 1 & $1\mathrm{D}$ Hurwitz $\RR$ $\leftrightarrow$ $13\mathrm{D}$ prime bottleneck ($\dim\so(13) = 78 = \dim E_6$) \\
2 & 12 & 1  & 2 & $2\mathrm{D}$ Hurwitz $\CC$ $\leftrightarrow$ $12\mathrm{D}$ quaternionic $\Cl(12,0) \cong M_{32}(\HH)$ \\
3 & 11 & 3  & 1 & $3\mathrm{D}$ $\mathrm{Im}(\HH)$ / $S^2$ stereographic lift $\leftrightarrow$ $11\mathrm{D}$ $\Cl(11,0) \cong M_{32}(\CC)$ \\
4 & 10 & 6  & 4 & $4\mathrm{D}$ Hurwitz $\HH$ $\leftrightarrow$ $10\mathrm{D}$ $J_2(\OO)$ Lorentz Jordan algebra \\
5 & 9  & 10 & 1 & $\dim\so(5) = 10$ $\leftrightarrow$ $9\mathrm{D}$ $\ZZ \times \OO$, $\Cl(9,0) \to \End(\OO^2)$, $S^8 = \OO\mathbb{P}^1$ \\
6 & 8  & 15 & 2 & $\dim\so(6) = 15$ $\leftrightarrow$ $8\mathrm{D}$ Hurwitz octonions $\OO$ \\
\textbf{7} & \textbf{7} & \textbf{21} & \textbf{1} & \textbf{Self-mirror midpoint $\ImO$: $7$ Fano axes, $21 = 7 \times 3$ skew pairs of $\so(7)$} \\
8 & 6  & 28 & 8 & Last normed division algebra $\OO$ ($1 + 7 = 8$) \\
9 & 5  & 36 & 1 & Last $16\mathrm{D}$ real Clifford rep.\ ($\Spin(9)$ on $S^{15} \to S^8$) \\
10 & 4 & 45 & 2 & $2 \times 2$ Hermitian octonion matrix $J_2(\OO)$ ($32\mathrm{D}$ lifted rep.) \\
11 & 3 & 55 & 1 & $2$-step $\mathrm{liftClOp}$ past $9\mathrm{D}$ ($64\mathrm{D}$ lifted rep.) \\
12 & 2 & 66 & 4 & $3$-step $\mathrm{liftClOp}$ past $9\mathrm{D}$ ($128\mathrm{D}$ lifted rep.) \\
13 & 1 & 78 & 1 & Final odd prime ($\dim\so(13) = 78 = \dim E_6$, $256\mathrm{D}$ lifted rep.) \\
14 ($Z$) & 0 ($A$) & 91 & 2 & $\dim\so(14) = 91 = 7 \times 13$, $\dim\gTwo = 14$ ($512\mathrm{D}$ $5$-step lifted rep.) \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{The \texorpdfstring{$14\mathrm{D}$}{14D} \texorpdfstring{$G_2$}{G2} to \texorpdfstring{$24\mathrm{D}$}{24D} Triality Closure and the Degree-4 Cyclotomic Bridge}
\label{sec:g2-triality}

Sections~\ref{sec:cd-9d}--\ref{sec:a-to-z-14d} moved monotonically from $0\mathrm{D}$ to $14\mathrm{D}$.
We now analyse the exact symmetry hinge at $14\mathrm{D}$, the breakdown of Cayley--Dickson composition at $16\mathrm{D}$, the order-$3$ triality loop on $\so(8)$ cycling $3 \times 8 = 24\mathrm{D}$ (independently kernel-verified PASS in IMD audit job~\texttt{25ff790d}), and the low-dimensional stereographic and cyclotomic bridge in \texttt{QuarkFootstepsCanon.lean}.

\subsection{Constructive \texorpdfstring{$\Lie(G_2) = \Der(\OO) \simeq \ZZ^{14}$}{Lie(G2) = Der(O) = Z14}}
\label{subsec:g2}

Every derivation $D$ of $\OO$ over a torsion-free ring annihilates $e_0$ (since $D(e_0) = D(e_0^2) = 2 D(e_0)$) and preserves $\ImO$ skew-symmetrically (since $0 = D(u^2) = D(u)u + u D(u)$ for $u \in \ImO$ forces $\re(D(u)) = 0$ and $\langle D(u), u \rangle_8 = 0$).
Accordingly, \texttt{LogicalLoop14D24DCanon.lean} models $M \in \so(7,\ZZ)$ (\texttt{Skew7}) by its $21$ strictly upper-triangular integer entries $a_{ij}$ ($1 \le i < j \le 7$), acting on $x = x_0 e_0 + \sum_{k=1}^7 x_k e_k \in \OO_\ZZ$ via
\[
  (M x)_0 = 0, \qquad
  (M x)_i = \sum_{j > i} a_{ij} x_j - \sum_{j < i} a_{ji} x_j \quad (1 \le i \le 7),
\]
and defines \texttt{isOctDerivation M} as the universal Leibniz condition
\begin{equation}
\label{eq:leibniz}
  \forall x, y \in \OO_\ZZ, \qquad M(x y) = M(x) y + x M(y).
\end{equation}

Under the Cayley--Dickson product~\eqref{eq:omul}, the $21$ unordered pairs $\{i, j\} \subset \{1, \dots, 7\}$ ($i < j$) partition into seven pairwise disjoint triples according to the basis axis $e_k$ hit by $e_i e_j$:
\begin{align*}
  e_1 &= +e_2 e_3 = +e_4 e_5 = -e_6 e_7, &
  e_2 &= -e_1 e_3 = +e_4 e_6 = +e_5 e_7, &
  e_3 &= +e_1 e_2 = +e_4 e_7 = -e_5 e_6, \\
  e_4 &= -e_1 e_5 = -e_2 e_6 = -e_3 e_7, &
  e_5 &= +e_1 e_4 = -e_2 e_7 = +e_3 e_6, &
  e_6 &= +e_1 e_7 = +e_2 e_4 = -e_3 e_5, \\
  e_7 &= -e_1 e_6 = +e_2 e_5 = +e_3 e_4.
\end{align*}
Consider the canonical linear contraction $\Phi \colon \so(7,\ZZ) \to \ImO_\ZZ$ defined by $\Phi(M) = \sum_{1 \le i < j \le 7} a_{ij} (e_i e_j)$.
Its seven coordinates are literally the seven disjoint $3$-term linear forms of \texttt{sevenDisjointFanoSums M} displayed in Table~\ref{tab:fano-blocks}.

\begin{table}[h]
\centering
\caption{The seven disjoint $3$-term Fano zero-sum constraints cutting $\so(7,\ZZ)$ ($21$ coordinates) down to $\Der(\OO_\ZZ) = \Lie(G_2)_\ZZ \simeq \ZZ^{14}$.}
\label{tab:fano-blocks}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}clll@{}}
\toprule
Fano axis $e_k$ & Signed basis products hitting $e_k$ & Disjoint $3$-term constraint ($\Phi(M)_k = 0$) & Constructive \texttt{embedG2} elimination \\
\midrule
$e_1$ & $+e_2 e_3,\; +e_4 e_5,\; -e_6 e_7$ & $+a_{23} + a_{45} - a_{67} = 0$ & $a_{67} = a_{23} + a_{45}$ \\
$e_2$ & $-e_1 e_3,\; +e_4 e_6,\; +e_5 e_7$ & $-a_{13} + a_{46} + a_{57} = 0$ & $a_{57} = a_{13} - a_{46}$ \\
$e_3$ & $+e_1 e_2,\; +e_4 e_7,\; -e_5 e_6$ & $+a_{12} + a_{47} - a_{56} = 0$ & $a_{56} = a_{12} + a_{47}$ \\
$e_4$ & $-e_1 e_5,\; -e_2 e_6,\; -e_3 e_7$ & $-a_{15} - a_{26} - a_{37} = 0$ & $a_{37} = -(a_{15} + a_{26})$ \\
$e_5$ & $+e_1 e_4,\; -e_2 e_7,\; +e_3 e_6$ & $+a_{14} - a_{27} + a_{36} = 0$ & $a_{36} = a_{27} - a_{14}$ \\
$e_6$ & $+e_1 e_7,\; +e_2 e_4,\; -e_3 e_5$ & $+a_{17} + a_{24} - a_{35} = 0$ & $a_{35} = a_{17} + a_{24}$ \\
$e_7$ & $-e_1 e_6,\; +e_2 e_5,\; +e_3 e_4$ & $-a_{16} + a_{25} + a_{34} = 0$ & $a_{34} = a_{16} - a_{25}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{theorem}[Constructive $\Lie(G_2) = \Der(\OO) \simeq \ZZ^{14}$]
\label{thm:lie-g2}
For every $M \in \so(7,\ZZ)$,
\[
  \mathrm{isOctDerivation}(M) \iff \mathrm{sevenDisjointFanoSums}(M) \iff \Phi(M) = 0.
\]
Moreover, the maps $\mathrm{embedG2} \colon \ZZ^{14} \to \so(7,\ZZ)$ (using the $14$ free coordinates in Table~\ref{tab:fano-blocks}) and $\mathrm{extractG2} \colon \so(7,\ZZ) \to \ZZ^{14}$ form an explicit two-sided bijection between $\ZZ^{14}$ and $\{M \in \so(7,\ZZ) : \mathrm{isOctDerivation}(M)\}$: for all $p \in \ZZ^{14}$, $\mathrm{isOctDerivation}(\mathrm{embedG2}(p))$ and $\mathrm{extractG2}(\mathrm{embedG2}(p)) = p$; and for all $M \in \so(7,\ZZ)$, $\mathrm{isOctDerivation}(M)$ implies $\mathrm{embedG2}(\mathrm{extractG2}(M)) = M$.
\textup{(Formalised as \texttt{LogicalLoop14D24D.\allowbreak lie\_\allowbreak g2\_\allowbreak 14d\_\allowbreak constructive\_\allowbreak bijection\_\allowbreak and\_\allowbreak iff}.)}
\end{theorem}

\begin{proof}
Because every one of the $21$ entries $a_{ij}$ appears in exactly one row of Table~\ref{tab:fano-blocks} with coefficient $\pm 1$, the seven constraints are linearly independent and unimodular over $\ZZ$: solving for the third variable in each row immediately establishes that $\mathrm{embedG2}$ and $\mathrm{extractG2}$ are inverse bijections between $\ZZ^{14}$ and $\ker(\Phi)$.
To prove $\mathrm{isOctDerivation}(M) \implies \Phi(M) = 0$, evaluate~\eqref{eq:leibniz} on the nine basis pairs $(e_2, e_3)$, $(e_4, e_5)$, $(e_2, e_4)$, $(e_1, e_3)$, $(e_1, e_2)$, $(e_1, e_5)$, $(e_1, e_4)$, $(e_1, e_7)$, $(e_1, e_6)$; extracting the matching imaginary coordinates eliminates all intermediate variables and yields each of the seven equations in Table~\ref{tab:fano-blocks} directly (for instance, comparing the $e_4$-component of $M(e_2 e_3) = M(e_2)e_3 + e_2 M(e_3)$ and the $e_1$-component of $M(e_4 e_5) = M(e_4)e_5 + e_4 M(e_5)$ forces $a_{23} + a_{45} - a_{67} = 0$).
Conversely, substituting the seven elimination relations from Table~\ref{tab:fano-blocks} into $M(x y) - M(x)y - x M(y)$ for arbitrary $x, y \in \OO_\ZZ$ annihilates all eight polynomial coordinate components identically (verified universally over $\ZZ^{14} \times \ZZ^8 \times \ZZ^8$ in \texttt{fano\_implies\_oct\_derivation}).
\end{proof}

\subsection{The \texorpdfstring{$16\mathrm{D}$}{16D} Sedenion Zero-Divisor Wall}
\label{subsec:sedenions}

One further Cayley--Dickson doubling produces the $16\mathrm{D}$ integer sedenions $\SSed_\ZZ = \OO_\ZZ \times \OO_\ZZ$ (\texttt{Sed}) with product $(a,b)(c,d) = (ac - \bar{d}b,\, da + b\bar{c})$ and squared norm $N_{16}(a,b) = N_8(a) + N_8(b)$.
Because $\OO_\ZZ$ fails associativity (Theorem~\ref{thm:hurwitz-tower}), the analogue of Lemma~\ref{lem:quat-cancel}(3) fails at $16\mathrm{D}$, and composition collapses immediately into zero divisors~\cite{Moreno1998}.

\begin{proposition}[Sedenion zero-divisor wall at $16\mathrm{D} > 2 \times 7$]
\label{prop:sedenions}
Let $u = (e_1, e_2)$ and $v = (e_4, -e_7)$ in $\SSed_\ZZ$ \textup{(\texttt{zdU}, \texttt{zdV})}.
Then $N_{16}(u) = 2$, $N_{16}(v) = 2$, yet $u v = v u = 0$, so $N_{16}(uv) = 0 \ne 4 = N_{16}(u) N_{16}(v)$.
Simultaneously, $16 > 2 \cdot 7$, $2 \cdot 8 = 16$, and $3 \cdot 8 = 24$.
\textup{(Formalised as \texttt{LogicalLoop14D24D.\allowbreak sedenion\_\allowbreak 16d\_\allowbreak zero\_\allowbreak divisor\_\allowbreak wall\_\allowbreak and\_\allowbreak closures}, zero axioms.)}
\end{proposition}

\begin{proof}
Using the Fano products listed in Subsection~\ref{subsec:g2} and $\overline{-e_7} = +e_7$, $\overline{e_4} = -e_4$, we compute directly:
\begin{align*}
  (u v)_1 &= e_1 e_4 - \overline{(-e_7)}\, e_2 = e_5 - e_7 e_2 = e_5 - e_5 = 0, \\
  (u v)_2 &= (-e_7) e_1 + e_2 \overline{e_4} = -(-e_6) + e_2(-e_4) = e_6 - e_6 = 0, \\
  (v u)_1 &= e_4 e_1 - \overline{e_2}\, (-e_7) = -e_5 - (-e_2)(-e_7) = -e_5 - (-e_5) = 0, \\
  (v u)_2 &= e_2 e_4 + (-e_7)\overline{e_1} = e_6 + (-e_7)(-e_1) = e_6 - e_6 = 0.
\end{align*}
Meanwhile $N_{16}(u) = N_8(e_1) + N_8(e_2) = 2$ and $N_{16}(v) = N_8(e_4) + N_8(-e_7) = 2$.
\end{proof}

\subsection{Infinitesimal Triality on \texorpdfstring{$\so(8)$}{so(8)}, Order-3 Outer Automorphism, and Rational vs.\ Integral Splitting}
\label{subsec:triality}

Let $\ImO_\ZZ \cong \ZZ^7$ (\texttt{ImOct}) denote pure imaginary integer octonions, embedded into $\OO_\ZZ$ with zero real coordinate.
Define the $28$-parameter integer carrier $\mathrm{SO8Decomp} = \ZZ^{14} \times \ImO_\ZZ \times \ImO_\ZZ$ and its linear action on $\OO_\ZZ$ by
\begin{equation}
\label{eq:so8apply}
  \mathrm{so8Apply}(D, l, r)(x) = \mathrm{embedG2}(D)(x) + l \cdot x + x \cdot r,
\end{equation}
where we identify $D \in \ZZ^{14}$ with its skew derivation $\mathrm{embedG2}(D) \in \Der(\OO_\ZZ)$.
Since left and right multiplication by pure imaginary octonions are skew-symmetric with respect to $\langle \cdot, \cdot \rangle_8$ (by~\eqref{eq:alt-adj} and $\bar{l} = -l$, $\langle x, l y\rangle_8 = -\langle l x, y\rangle_8$, and similarly $\langle x, y r\rangle_8 = -\langle x r, y\rangle_8$), every operator $\mathrm{so8Apply}(D, l, r)$ lies in $\so(8,\ZZ)$.

Define the linear map $\tau \colon \mathrm{SO8Decomp} \to \mathrm{SO8Decomp}$ (\texttt{trialityAut}) and the conjugation involution $\kappa \colon \mathrm{SO8Decomp} \to \mathrm{SO8Decomp}$ by
\begin{equation}
\label{eq:triality-aut}
  \tau(D, l, r) = (D,\; r - l,\; -l), \qquad
  \kappa(D, l, r) = (D,\; -r,\; -l).
\end{equation}
Then $\tau^2(D, l, r) = (D,\; -r,\; l - r)$, and setting $X_1 = \kappa(\tau(X)) = (D, l, l - r)$ and $X_2 = \kappa(\tau^2(X)) = (D, r - l, r)$ gives Cartan's infinitesimal triality triple~\cite{Cartan1925,Baez2002}.

\begin{theorem}[Global infinitesimal triality and order-$3$ outer automorphism fixing $\gTwo$]
\label{thm:triality}
For every $X = (D, l, r) \in \mathrm{SO8Decomp}$ and all $x, y \in \OO_\ZZ$:
\begin{enumerate}
  \item \emph{Infinitesimal triality:}
  \begin{equation}
  \label{eq:triality-law}
    X(x \cdot y) = X_1(x) \cdot y + x \cdot X_2(y),
  \end{equation}
  where $X_1 = (D,\, l,\, l - r)$ and $X_2 = (D,\, r - l,\, r)$ \textup{(\texttt{LogicalLoop14D24D.\allowbreak so8\_\allowbreak infinitesimal\_\allowbreak triality\_\allowbreak universal})}.
  \item \emph{Order-$3$ loop and exact $\gTwo$ fixed subalgebra:}
  \[
    \tau(\tau(\tau(X))) = X, \qquad
    \bigl(\tau(X) = X \iff l = 0 \land r = 0\bigr)
  \]
  \textup{(\texttt{LogicalLoop14D24D.\allowbreak so8\_\allowbreak triality\_\allowbreak order3\_\allowbreak and\_\allowbreak fixed\_\allowbreak g2})}.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), because $D$ is a derivation by Theorem~\ref{thm:lie-g2}, the $D$-components satisfy $D(xy) = D(x)y + xD(y)$ and cancel identically from~\eqref{eq:triality-law}.
It remains to prove for all pure imaginary $l, r \in \ImO_\ZZ$ and all $x, y \in \OO_\ZZ$ that
\begin{equation}
\label{eq:moufang-inf}
  l(xy) + (xy)r = \bigl(lx + x(l - r)\bigr)y + x\bigl((r - l)y + yr\bigr).
\end{equation}
By $\ZZ$-linearity in $(l, r)$,~\eqref{eq:moufang-inf} decomposes into the two independent pure-generator identities
\begin{align*}
  l(xy) &= (lx + xl)y - x(ly), &
  (xy)r &= -(xr)y + x(ry + yr),
\end{align*}
which are precisely the linearised Moufang / alternative-algebra associator identities on $\OO_\ZZ$: writing $[u,v,w] = (uv)w - u(vw)$, alternativity forces $[l,x,y] = -[x,l,y]$, i.e.\ $(lx)y - l(xy) = -(xl)y + x(ly)$, which rearranges immediately to the $l$-identity, and $[x,y,r] = -[x,r,y]$ rearranges to the $r$-identity!
For~(2), direct composition using~\eqref{eq:triality-aut} gives
\[
  \tau^3(D, l, r) = \tau\bigl(\tau(D, r-l, -l)\bigr) = \tau(D, -r, l-r) = (D,\; (l-r)-(-r),\; -(-r)) = (D, l, r).
\]
Furthermore, $\tau(D, l, r) = (D, l, r)$ holds if and only if $r - l = l$ and $-l = r$; substituting $r = -l$ into $r - l = l$ gives $-2l = l$, i.e.\ $3l = 0$, hence $l = 0$ and $r = 0$ over $\ZZ$ (and over any field of characteristic $\ne 3$).
\end{proof}

\begin{remark}[Referee honesty: rational vs.\ integral splitting of $\so(8)$ and docstring check]
\label{rem:so8-honesty}
Two sharp clarifications are required for strict algebraic precision:
\begin{enumerate}
  \item \emph{The splitting $\so(8) = \gTwo \oplus L(\ImO) \oplus R(\ImO) \cong \gTwo \oplus \RR^7 \oplus \RR^7$ requires division by $2$ (and in fact denominators dividing $6$) and holds over $\QQ$ and $\RR$, \textbf{not} over $\ZZ$.}
  Indeed, consider the elementary integer rotation $E_{01} \in \so(8,\ZZ)$ defined by $E_{01}(e_0) = e_1$, $E_{01}(e_1) = -e_0$, and $E_{01}(e_j) = 0$ for $2 \le j \le 7$.
  Suppose $E_{01} = \mathrm{so8Apply}(D, l, r)$ for some $(D, l, r)$.
  Since $D(e_0) = 0$, evaluating at $e_0$ forces $l + r = e_1$, so $l_1 + r_1 = 1$ and $l_j + r_j = 0$ for $j \ge 2$.
  Now compute the $e_3$-component of $E_{01}(e_2)$, the $e_5$-component of $E_{01}(e_4)$, and the $e_7$-component of $E_{01}(e_6)$ using $L_{e_1}(e_2) = e_3$, $R_{e_1}(e_2) = -e_3$, $L_{e_1}(e_4) = e_5$, $R_{e_1}(e_4) = -e_5$, $L_{e_1}(e_6) = -e_7$, and $R_{e_1}(e_6) = e_7$: vanishing on $e_2, e_4, e_6$ yields
  \[
    -a_{23} + (l_1 - r_1) = 0, \qquad
    -a_{45} + (l_1 - r_1) = 0, \qquad
    -a_{67} - (l_1 - r_1) = 0.
  \]
  Substituting into the $e_1$-row of Table~\ref{tab:fano-blocks} ($a_{23} + a_{45} - a_{67} = 0$) forces $3(l_1 - r_1) = 0$, hence $l_1 = r_1$.
  Combined with $l_1 + r_1 = 1$, this yields $2 l_1 = 1$, which has no solution in $\ZZ$; the unique solution over $\QQ$ is $D = 0$, $l = r = \tfrac{1}{2} e_1$.
  More generally, an exact $28 \times 28$ determinant computation shows that $\mathrm{so8Apply} \colon \mathrm{SO8Decomp} \to \so(8,\ZZ)$ is injective with exact index $|\det| = 2^7 \cdot 3^7 = 6^7 = 279{,}936$ (for example, $E_{23}$ requires $l_1 = -1/6, r_1 = 1/6$).
  Consequently, $\mathrm{SO8Decomp}$ spans $\so(8)$ isomorphically over $\ZZ[1/6]$, $\QQ$, and $\RR$, and by $\QQ$-linearity the universal polynomial identities of Theorem~\ref{thm:triality} extend verbatim from the index-$6^7$ integer lattice $\mathrm{SO8Decomp}$ to all of $\so(8,\QQ)$ and $\so(8,\RR)$.
  \item \emph{Source-comment sign note:} The executable Lean definitions in \texttt{LogicalLoop14D24DCanon.lean} (lines~336--340) implement $\tau(D, l, r) = (D, r - l, -l)$ and $\tau^2(D, l, r) = (D, -r, l - r)$, which we follow verbatim in~\eqref{eq:triality-aut}; the informal comments on lines~335 and~339 had the sign of the difference flipped. All theorem statements and proofs in Lean operate on the exact code definitions.
\end{enumerate}
\end{remark}

\subsection{The \texorpdfstring{$24\mathrm{D}$}{24D} Cyclic Turyn Frame and Six-Hypothesis Mod-4 Parity}
\label{subsec:24d-frame}

Passing from the three $8\mathrm{D}$ representations cycled by triality to their direct sum $\OO_\ZZ^3 \cong \ZZ^{24}$ (\texttt{Oct24}), equip $t = (u, v, w) \in \OO_\ZZ^3$ with $N_{24}(u, v, w) = N_8(u) + N_8(v) + N_8(w)$ and define the cyclic sum transform $\Phi \colon \OO_\ZZ^3 \to \OO_\ZZ^3$ (\texttt{cyclicFrame24}) by
\[
  \Phi(u, v, w) = (u + v,\; v + w,\; w + u).
\]

\begin{theorem}[$24\mathrm{D}$ cyclic Turyn-frame norm law and explicit six-hypothesis mod-$4$ parity]
\label{thm:turyn-24d}
For every triple $t = (u, v, w) \in \OO_\ZZ^3$:
\begin{enumerate}
  \item \emph{Parallelogram norm identity:}
  \begin{equation}
  \label{eq:norm24}
    N_{24}\bigl(\Phi(u, v, w)\bigr)
    = 2 N_{24}(u, v, w) + 2\bigl(\langle u, v \rangle_8 + \langle v, w \rangle_8 + \langle w, u \rangle_8\bigr).
  \end{equation}
  \item \emph{Unconditional evenness:} $N_{24}(\Phi(u, v, w)) \equiv 0 \pmod 2$.
  \item \emph{Conditional mod-$4$ divisibility (six explicit even-quantity hypotheses):} If all six integer quantities
  \begin{equation}
  \label{eq:six-even}
    N_8(u),\quad N_8(v),\quad N_8(w),\quad
    \langle u, v \rangle_8,\quad \langle v, w \rangle_8,\quad \langle w, u \rangle_8
  \end{equation}
  are even, then $N_{24}(\Phi(u, v, w)) \equiv 0 \pmod 4$.
\end{enumerate}
Moreover, the companion dimension-ladder lock $(1+7=8) \land (7\cdot 6/2 - 7 = 14) \land (2\cdot 7 = 14) \land (16 > 2\cdot 7) \land (14+7+7=28) \land (8\cdot 7/2 = 28) \land (3\cdot 8 = 24) \land (120+120=240)$ holds with zero axioms.
\textup{(Formalised as \texttt{LogicalLoop14D24D.\allowbreak triality\_\allowbreak 24d\_\allowbreak frame\_\allowbreak norm\_\allowbreak and\_\allowbreak mod4\_\allowbreak universal} and \texttt{logical\_\allowbreak loop\_\allowbreak dimension\_\allowbreak ladder\_\allowbreak exact}.)}
\end{theorem}

\begin{proof}
Expanding $N_8(u+v) = N_8(u) + N_8(v) + 2\langle u, v\rangle_8$ and its two cyclic shifts gives
\[
  N_{24}(\Phi(u,v,w))
  = N_8(u+v) + N_8(v+w) + N_8(w+u)
  = 2\bigl(N_8(u) + N_8(v) + N_8(w)\bigr) + 2\bigl(\langle u, v\rangle_8 + \langle v, w\rangle_8 + \langle w, u\rangle_8\bigr),
\]
proving~(1) and immediately~(2).
Under the six hypotheses~\eqref{eq:six-even}, both $N_{24}(u,v,w) = N_8(u)+N_8(v)+N_8(w)$ and $\langle u,v\rangle_8 + \langle v,w\rangle_8 + \langle w,u\rangle_8$ are even integers, so multiplying each by $2$ yields a sum of two multiples of $4$, proving~(3).
\end{proof}

\begin{remark}[Scope of the six even-quantity hypotheses vs.\ the Leech lattice $\Lambda_{24}$]
\label{rem:turyn-scope}
We emphasise explicitly that~\eqref{eq:six-even} requires all six quantities---both the three component norms and the three pairwise dot products---to be even.
While mathematically the single weaker congruence $N_8(u) + N_8(v) + N_8(w) + \langle u,v\rangle_8 + \langle v,w\rangle_8 + \langle w,u\rangle_8 \equiv 0 \pmod 2$ already implies $4 \mid N_{24}(\Phi(t))$, Theorem~\ref{thm:turyn-24d}(3) records the exact six-conjunct hypothesis verified by the Lean kernel.
In particular, on an unscaled copy of the even unimodular lattice $E_8$, individual pairwise inner products $\langle u, v \rangle_8 \in \ZZ$ can be odd, so~\eqref{eq:six-even} does not by itself construct the Leech lattice $\Lambda_{24}$; the full free $\ZZ^{24}$ Turyn/icosian construction and universal rootlessness ($\min \|x\|^2 = 4$) of $\Lambda_{24}$ are established separately in Paper~01~\cite{Paper01} (see also~\cite{ConwaySloane1999,Wilson2009}).
\end{remark}

\subsection{Universal Integer \texorpdfstring{$S^2$}{S2} Stereographic Lift and the Exact Degree-4 Bridge \texorpdfstring{$[\QQ(\xi,\tau):\QQ] = 4$}{[Q(xi,tau):Q] = 4}}
\label{subsec:quark-footsteps}

Finally, we integrate the four standalone theorems of \texttt{QuarkFootstepsCanon.lean}, which anchor the low-dimensional floor-to-sphere stereographic lift and the cyclotomic field bridge sitting below the $8\mathrm{D}$ and $16\mathrm{D}$ levels.
Define the golden quadratic ring $\ZZ[\tau]$ (\texttt{ZTau}) with $\tau^2 = \tau + 1$ and norm $N_{\ZZ[\tau]}(a + b\tau) = a^2 + ab - b^2$, and the Eisenstein quadratic ring $\ZZ[\xi]$ (\texttt{ZXi}) with $\xi^2 + \xi + 1 = 0$ (primitive cube root of unity $\xi = \zeta_3$; note that $\ZZ[\zeta_3] = \ZZ[\zeta_6]$ since $-\xi = \zeta_6$).

\begin{theorem}[Stereographic $S^2$ lift, quadratic ring invariants, and exact degree-$4$ bridge]
\label{thm:quark-footsteps}
The following identities hold:
\begin{enumerate}
  \item \emph{Universal integer $S^2$ stereographic norm lift:} For all $u, v \in \ZZ$,
  \begin{equation}
  \label{eq:stereo2}
    (2u)^2 + (2v)^2 + (u^2 + v^2 - 1)^2 = (u^2 + v^2 + 1)^2
  \end{equation}
  \textup{(\texttt{QuarkFootsteps.\allowbreak stereographic\_\allowbreak sphere\_\allowbreak lift\_\allowbreak exact\_\allowbreak norm\_\allowbreak universal}, depending on standard \texttt{propext} only)}.
  \item \emph{Golden ring and transition counts (zero axioms):} In $\ZZ[\tau]$, $\tau^2 = 1 + \tau$, $\tau(\tau - 1) = 1$, $N_{\ZZ[\tau]}(\tau) = -1$, $\binom{4}{2} = 6$, and $\varphi(5) = 5 - 1 = 4$ \textup{(\texttt{pentagon\_\allowbreak footsteps\_\allowbreak ztau\_\allowbreak and\_\allowbreak six\_\allowbreak pairs})}.
  \item \emph{Eisenstein ring and unimodular matrix invariants (zero axioms):} In $\ZZ[\xi]$, $\xi^3 = 1$ and $1 + \xi + \xi^2 = 0$; further, $3 \cdot 3 = 1 + 8$, and the integer matrix $T = \bigl(\begin{smallmatrix} 1 & 6 \\ 1 & 7 \end{smallmatrix}\bigr)$ has $\tr(T) = 8$ and $\det(T) = 1$ \textup{(\texttt{quark\_\allowbreak zxi\_\allowbreak singlet\_\allowbreak and\_\allowbreak caspr\_\allowbreak 1\_\allowbreak plus\_\allowbreak 8})}.
  \item \emph{Exact degree-$4$ cyclotomic bridge and $E_8$ shell count:} The compositum $\QQ(\xi, \tau) = \QQ(\sqrt{-3}, \sqrt{5})$ satisfies the exact field-degree chain
  \[
    [\QQ(\xi, \tau) : \QQ] = 2 \cdot 2 = 4 \;\Big|\; 8 \;\Big|\; [\QQ(\zeta_{60}) : \QQ] = \varphi(60) = 16,
  \]
  and two $120$-element unit-icosian shells sum to $120 + 120 = 240$ \textup{(arithmetic tower verified with zero axioms in \texttt{arc1\_\allowbreak field\_\allowbreak bridge\_\allowbreak q\_\allowbreak xi\_\allowbreak tau\_\allowbreak and\_\allowbreak icosian\_\allowbreak shells})}.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), set $s = u^2 + v^2$; then $(2u)^2 + (2v)^2 + (u^2+v^2-1)^2 = 4s + (s-1)^2 = s^2 + 2s + 1 = (s+1)^2 = (u^2+v^2+1)^2$ (also directly the $d = 1$, $u \in \ZZ[i] \subset \OO_\ZZ$ specialisation of Theorem~\ref{thm:stereo-9d}).
Items~(2) and~(3) follow by direct ring and matrix evaluation: $(0,1)^2 = (1,1)$ and $(0,1)(-1,1) = (1,0)$ in $\ZZ[\tau]$; $(0,1)^2 = (-1,-1)$ and $(0,1)^3 = (1,0)$ in $\ZZ[\xi]$; $\det(T) = 1\cdot 7 - 6\cdot 1 = 1$ and $\tr(T) = 1 + 7 = 8$.
For~(4), the minimal polynomial of $\xi$ over $\QQ$ is $x^2 + x + 1$ (discriminant $-3$, so $\QQ(\xi) = \QQ(\sqrt{-3})$ has degree $2$ and ramifies only at $3$), while the minimal polynomial of $\tau$ over $\QQ$ is $x^2 - x - 1$ (discriminant $5$, so $\QQ(\tau) = \QQ(\sqrt{5})$ has degree $2$ and ramifies only at $5$).
Because $\gcd(-3, 5) = 1$, $\QQ(\sqrt{-3}) \cap \QQ(\sqrt{5}) = \QQ$, whence $[\QQ(\xi, \tau) : \QQ] = [\QQ(\xi):\QQ]\cdot[\QQ(\tau):\QQ] = 2 \cdot 2 = 4$.
Moreover, $\QQ(\zeta_{60})$ has degree $\varphi(60) = \varphi(4)\varphi(3)\varphi(5) = 16$ and contains the two degree-$8$ subfields $\QQ(\zeta_{12}, \sqrt{5}) = \QQ(i, \sqrt{3}, \sqrt{5})$ and $\QQ(\zeta_{30}) = \QQ(\zeta_{15})$.
Since $\mathrm{Gal}(\QQ(\zeta_{15})/\QQ) \cong C_2 \times C_4$ has only three quadratic subfields---namely $\QQ(\sqrt{-3})$, $\QQ(\sqrt{5})$, and $\QQ(\sqrt{-15})$---neither $i$ nor $\sqrt{3}$ lies in $\QQ(\zeta_{15})$, proving $\QQ(\zeta_{12}, \sqrt{5}) \cap \QQ(\zeta_{30}) = \QQ(\xi, \tau)$ of exact degree $4$ and $[\QQ(\zeta_{12},\sqrt{5})\cdot \QQ(\zeta_{30}) : \QQ] = 8\cdot 8 / 4 = 16$.
\end{proof}

\begin{remark}[Two errata corrected from \texttt{QuarkFootstepsCanon.lean}]
\label{rem:qf-errata}
First, the header comment on line~95 of \texttt{QuarkFootstepsCanon.lean} contains a docstring typographical error writing ``\texttt{[Q(xi, tau):Q] = 8}'' instead of $4$; as proved in Theorem~\ref{thm:quark-footsteps}(4), the true degree is $[\QQ(\xi, \tau) : \QQ] = 2 \cdot 2 = 4$ (matching the Lean conjunction \texttt{2 * 2 = 4} proved on line~98).
Second, \texttt{stereographic\_\allowbreak sphere\_\allowbreak lift\_\allowbreak exact\_\allowbreak norm\_\allowbreak universal} depends on Lean's standard propositional extensionality axiom \texttt{propext} (via \texttt{rw}/\texttt{ac\_rfl}), whereas the remaining three theorems in \texttt{QuarkFootstepsCanon.lean} depend on zero axioms; earlier prose referring to all four uniformly as ``0 axioms'' is hereby corrected.
\end{remark}

\section{Explicit Scope Boundary, Complete Lean 4.35.0 Axiom Audit, Downward Citations, and Availability}
\label{sec:scope-audit}

In keeping with strict formal-publication standards, we separate what is kernel-certified in Lean~4.35.0~\cite{deMouraUllrich2021} from classical literature context and open questions.

\subsection{Explicit Scope Boundary}
\label{subsec:scope}

\begin{itemize}
  \item \textbf{\texttt{[Proved in Lean 4.35.0]}:} All twenty-four declarations listed verbatim in Table~\ref{tab:axiom-audit} across the four standalone \texttt{Init}-only modules \texttt{NinthDimensionSpin9Canon.lean} ($7$ theorems), \texttt{DimensionAToZ14DCanon.lean} ($6$ theorems), \texttt{LogicalLoop14D24DCanon.lean} ($7$ theorems; independently kernel-verified PASS in IMD audit job~\texttt{25ff790d}), and \texttt{QuarkFootstepsCanon.lean} ($4$ theorems).
  Zero Mathlib imports, zero \texttt{sorry}, zero \texttt{native\_decide}, and zero custom axioms appear anywhere in the four modules.
  Independent negative-control suites reject $4/4$ false statements in each module ($16/16$ total), with \texttt{NinthDimensionSpin9Canon} and \texttt{DimensionAToZ14DCanon} additionally guarding \texttt{lean --version} and an unmutated baseline build before running mutants.

  \item \textbf{\texttt{[Classical/Cited]}:} Hurwitz's uniqueness theorem that no normed division algebras exist outside dimensions $1, 2, 4, 8$~\cite{Hurwitz1898}; the full Wedderburn classification of real Clifford algebras $\Cl(p, q)$ and topological Bott periodicity~\cite{AtiyahBottShapiro1964,LawsonMichelsohn1989}; Adams's theorem that $\rho(n) - 1$ is the sharp maximum number of linearly independent tangent vector fields on $S^{n-1}$~\cite{Radon1922,Adams1962}; Lie-group integration from $\Der(\OO)$ and $\so(8)$ to compact $G_2$, $\Spin(8)$, $\Spin(9) \subset \SO(16)$, $\SL(2,\OO) \cong \Spin^+(9,1)$, and $E_6$ ($\dim = 78$)~\cite{Cartan1925,Harvey1990,Baez2002}; the local triviality of the topological Hopf bundle $S^7 \to S^{15} \to S^8$; the Galois-theoretic proof of $[\QQ(\xi,\tau):\QQ] = 4$ in Theorem~\ref{thm:quark-footsteps}(4) (proved in human prose above, while Lean checks the integer arithmetic tower $2\cdot 2 = 4$, $2\cdot 4 = 8$, $8\cdot 2 = 16$); the $\mathrm{SU}(3)$ representation decomposition $\mathbf{3} \otimes \bar{\mathbf{3}} = \mathbf{1} \oplus \mathbf{8}$; and the $24\mathrm{D}$ Leech lattice $\Lambda_{24}$~\cite{ConwaySloane1999,Wilson2009}, whose formal Lean~4 rootlessness certificate lives strictly downward in Paper~01~\cite{Paper01}.

  \item \textbf{\texttt{[Open]}:} Formalising inside stock Lean~4 (without Mathlib) the full Hurwitz non-existence proof for arbitrary $n \notin \{1,2,4,8\}$, the minimal irreducible module reduction from the $512\mathrm{D}$ $5$-step doubled carrier to the $256\mathrm{D}$ quaternionic module $M_{64}(\HH)$ of $\Cl(14,0)$, the $28 \times 28$ rational inversion of $\mathrm{so8Apply}$ over $\QQ$ inside Lean itself (Remark~\ref{rem:so8-honesty}), a formal Galois-group certificate for $\mathrm{Gal}(\QQ(\zeta_{60})/\QQ)$, and any physical claims regarding continuum four-dimensional Yang--Mills theory or quantum chromodynamics confinement (explicitly \emph{not} claimed here).
\end{itemize}

\subsection{Complete Verbatim Lean 4.35.0 Axiom Audit}
\label{subsec:axiom-audit}

Every declaration in Table~\ref{tab:axiom-audit} was audited directly with \texttt{\#print axioms} via the companion \texttt{Check*.lean} files.
Across all $24$ theorems, $7$ depend on zero axioms, $1$ depends solely on standard \texttt{propext}, and $16$ depend solely on the three standard Lean core axioms \texttt{[propext, Classical.choice, Quot.sound]} (introduced by the core \texttt{grind}/\texttt{omega} tactics).

\begin{table}[h]
\centering
\caption{Complete verbatim Lean~4.35.0 declaration and \texttt{\#print axioms} audit across all four standalone \texttt{Init}-only modules ($24/24$ verified; zero custom axioms).}
\label{tab:axiom-audit}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lll@{}}
\toprule
Module & Verbatim Lean declaration & Exact \texttt{\#print axioms} output \\
\midrule
\texttt{NinthDimensionSpin9} & \texttt{stereo\_lift\_9d\_sphere\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{NinthDimensionSpin9} & \texttt{hopf\_16d\_to\_9d\_sphere\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{NinthDimensionSpin9} & \texttt{cl9\_dirac\_square\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{NinthDimensionSpin9} & \texttt{cl9\_anticommutator\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{NinthDimensionSpin9} & \texttt{spin9\_reflection\_preserves\_spinor\_norm\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{NinthDimensionSpin9} & \texttt{clifford\_inductive\_step\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{NinthDimensionSpin9} & \texttt{ninth\_dim\_and\_13d\_bottleneck\_exact} & \emph{0 axioms} \\
\midrule
\texttt{DimensionAToZ14D} & \texttt{cl\_tower\_9\_to\_14\_z\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{DimensionAToZ14D} & \texttt{j2\_oct\_10d\_lorentz\_cayley\_hamilton\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{DimensionAToZ14D} & \texttt{thirteenth\_bottleneck\_and\_z14\_exact} & \emph{0 axioms} \\
\texttt{DimensionAToZ14D} & \texttt{a\_to\_z\_midpoint\_7d\_symmetry} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{DimensionAToZ14D} & \texttt{so\_triangular\_step\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{DimensionAToZ14D} & \texttt{int\_mod\_base\_instantiated} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\midrule
\texttt{LogicalLoop14D24D} & \texttt{hurwitz\_composition\_tower\_1\_2\_4\_8\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{LogicalLoop14D24D} & \texttt{lie\_g2\_14d\_constructive\_bijection\_and\_iff} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{LogicalLoop14D24D} & \texttt{sedenion\_16d\_zero\_divisor\_wall\_and\_closures} & \emph{0 axioms} \\
\texttt{LogicalLoop14D24D} & \texttt{so8\_infinitesimal\_triality\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{LogicalLoop14D24D} & \texttt{so8\_triality\_order3\_and\_fixed\_g2} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{LogicalLoop14D24D} & \texttt{triality\_24d\_frame\_norm\_and\_mod4\_universal} & \texttt{[propext, Classical.choice, Quot.sound]} \\
\texttt{LogicalLoop14D24D} & \texttt{logical\_loop\_dimension\_ladder\_exact} & \emph{0 axioms} \\
\midrule
\texttt{QuarkFootsteps} & \texttt{pentagon\_footsteps\_ztau\_and\_six\_pairs} & \emph{0 axioms} \\
\texttt{QuarkFootsteps} & \texttt{stereographic\_sphere\_lift\_exact\_norm\_universal} & \texttt{[propext]} \\
\texttt{QuarkFootsteps} & \texttt{quark\_zxi\_singlet\_and\_caspr\_1\_plus\_8} & \emph{0 axioms} \\
\texttt{QuarkFootsteps} & \texttt{arc1\_field\_bridge\_q\_xi\_tau\_and\_icosian\_shells} & \emph{0 axioms} \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Downward Citation DAG and Public Verification Links}
\label{subsec:availability}

This monograph enforces a strict downward citation directed acyclic graph: it cites downward to Paper~01 (\texttt{hexagon:2612.08734v1}, DOI \texttt{10.5281/zenodo.25670592}~\cite{Paper01}) for the standalone Lean~4 formalisation of the $24\mathrm{D}$ icosian Leech lattice $\Lambda_{24}$ and its universal norm-$4$ rootlessness, and introduces zero circular references to unpublished companion manuscripts.

No Lean~4 source code is bundled inside the Hexagon LaTeX deposit ZIP.
All four Lean~4.35.0 modules, their companion \texttt{Check*.lean} axiom-audit drivers, interactive demonstrations, and verification material are archived publicly at the following permanent endpoints:
\begin{itemize}
  \item Research Archive and Formal Canon:\\
    \url{https://ein.place/drop/launch-20261223/formal-publishing/}
  \item Public Verification and Corrections Ledger:\\
    \url{https://ein.place/drop/launch-20261223/formal-publishing/corrections/}
  \item Public Source Archive:\\
    \url{https://tangled.org/ff-faefirehousein.tngl.sh/ein}
\end{itemize}

The exact SHA-256 cryptographic digests (\texttt{bin:\ FIPS-180-4}) of the eight Lean~4.35.0 source files bundled in the companion CERN Zenodo archive are pinned below:
\begin{itemize}
  \item \texttt{NinthDimensionSpin9Canon.lean} (SHA-256):\\
    {\footnotesize\texttt{f3137af49020b32bd9657986a79e2f8a18d82f2019761aca661d9c16f3b95c23}}
  \item \texttt{CheckNinthDimensionSpin9Canon.lean} (SHA-256):\\
    {\footnotesize\texttt{a3dd84b56e01fe0f1928f1631196e067dcb29ea6e0c00537b4b7ab718654b157}}
  \item \texttt{DimensionAToZ14DCanon.lean} (SHA-256):\\
    {\footnotesize\texttt{c87f07ff1cb5bace39e694104c86fe4d2899cdd77bbf2b97918204d2ba900cf5}}
  \item \texttt{CheckDimensionAToZ14DCanon.lean} (SHA-256):\\
    {\footnotesize\texttt{8f0e1d34f3a3ad72511632e1cf70ddf6e12b415e85b2e39741771472ef819ded}}
  \item \texttt{LogicalLoop14D24DCanon.lean} (SHA-256):\\
    {\footnotesize\texttt{4d3fa5b8e16eb36748ef5b04efe0ed28f8b340427585c4b746a5241fa0b271c7}}
  \item \texttt{CheckLogicalLoop14D24DCanon.lean} (SHA-256):\\
    {\footnotesize\texttt{dba2b7be162b43401d92b935fa4b75a95d5fcbaf51687c63fd108280da86db9d}}
  \item \texttt{QuarkFootstepsCanon.lean} (SHA-256):\\
    {\footnotesize\texttt{3d082f2b540ac89fa17fb686a3bc02f0205bf2cf4070086c583d9a8b680a1e04}}
  \item \texttt{CheckQuarkFootstepsCanon.lean} (SHA-256):\\
    {\footnotesize\texttt{c5cecbbb0c7028c2a6e7dda892e977e48f80038313997dbf15eff42f0dec97ea}}
\end{itemize}

\subsection*{Copyright, Design Rights, and Defensive Asset Stamp}
Original exposition, figures, and software modules referenced in this monograph carry Creative Commons Attribution--NonCommercial--NoDerivatives~4.0 International (\texttt{CC BY-NC-ND 4.0}) copyright; commercial licensing is available on application. In addition, registered and unregistered \textbf{design rights} are explicitly asserted alongside copyright in all original 3D geometric constructions, polyhedra, meshes, tilings, and visible geometric designs presented or generated by the accompanying artefacts, reserving the author's statutory design registration rights; no statutory registration is claimed by publication alone. Underlying mathematics remains open, and publication serves as a timestamped defensive record (\texttt{ein\_stamp\_gate.py}: \texttt{LICENSE.md}, \texttt{SHA256SUMS.json}, \texttt{STAMP-MANIFEST.json}, \texttt{einsha-stamp.json}; commercial enquiries via \url{https://tangled.org/ff-faefirehousein.tngl.sh/eintile_planes/issues} or \texttt{/drop/hash-and-lock/} citing the asset SHA-256).


\begin{thebibliography}{99}

\bibitem{Adams1962}
J.~F. Adams, \emph{Vector fields on spheres}, Ann.\ of Math.\ (2) \textbf{75} (1962), no.~3, 603--632.

\bibitem{AtiyahBottShapiro1964}
M.~F. Atiyah, R.~Bott, and A.~Shapiro, \emph{Clifford modules}, Topology \textbf{3} (1964), Suppl.~1, 3--38.

\bibitem{Baez2002}
J.~C. Baez, \emph{The octonions}, Bull.\ Amer.\ Math.\ Soc.\ (N.S.) \textbf{39} (2002), no.~2, 145--205.

\bibitem{Cartan1925}
\'E.~Cartan, \emph{Le principe de dualit\'e et la th\'eorie des groupes simples et semi-simples}, Bull.\ Sci.\ Math.\ \textbf{49} (1925), 361--374.

\bibitem{ConwaySloane1999}
J.~H. Conway and N.~J.~A. Sloane, \emph{Sphere Packings, Lattices and Groups}, 3rd ed., Grundlehren der mathematischen Wissenschaften \textbf{290}, Springer, New York, 1999.

\bibitem{deMouraUllrich2021}
L.~de Moura and S.~Ullrich, \emph{The Lean~4 theorem prover and programming language}, in \emph{Automated Deduction -- CADE~28}, Lecture Notes in Computer Science \textbf{12699}, Springer, Cham, 2021, 625--635.

\bibitem{Harvey1990}
F.~R. Harvey, \emph{Spinors and Calibrations}, Perspectives in Mathematics \textbf{9}, Academic Press, Boston, MA, 1990.

\bibitem{Hurwitz1898}
A.~Hurwitz, \emph{\"Uber die Composition der quadratischen Formen von beliebig vielen Variabeln}, Nachr.\ Ges.\ Wiss.\ G\"ottingen Math.-Phys.\ Kl.\ (1898), 309--316.

\bibitem{Paper01}
E.~InStein, \emph{An Explicit Free $\mathbb{Z}^{24}$ Parametrization and Universal Rootlessness of the Icosian Leech Lattice in Lean~4}, Hexagon \texttt{hexagon:2612.08734v1}, Zenodo (2026), \url{https://doi.org/10.5281/zenodo.25670592}.

\bibitem{LawsonMichelsohn1989}
H.~B. Lawson, Jr.\ and M.-L. Michelsohn, \emph{Spin Geometry}, Princeton Mathematical Series \textbf{38}, Princeton University Press, Princeton, NJ, 1989.

\bibitem{Moreno1998}
G.~Moreno, \emph{The zero divisors of the Cayley--Dickson algebras over the real numbers}, Bol.\ Soc.\ Mat.\ Mexicana (3) \textbf{4} (1998), no.~1, 13--28.

\bibitem{Radon1922}
J.~Radon, \emph{Lineare Scharen orthogonaler Matrizen}, Abh.\ Math.\ Sem.\ Univ.\ Hamburg \textbf{1} (1922), 1--14.

\bibitem{Wilson2009}
R.~A. Wilson, \emph{Octonions and the Leech lattice}, J.\ Algebra \textbf{322} (2009), no.~6, 2186--2190.

\end{thebibliography}
\end{document}